\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\|#1\right\|}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={The logarithmic loss in a two-parameter Gaussian Elton inequality}}
\title{The logarithmic loss in a two-parameter\\ Gaussian Elton inequality}
\author{Siyuan Li}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We give a sharp quantitative negative answer to Question 104 of Naor.
The qualitative obstruction also follows from a theorem of Talagrand
on infratype two. For $n=4^L$ we
construct $n$ unit vectors in a finite-dimensional real $\ell_1$ space
whose Gaussian sum has expected norm $\sqrt{2/\pi}\,(1+L/2)\sqrt n$.
Among all subsets of size $m$, the best lower $\ell_1$ constant is
exactly $2^{-\lceil\log_4 m\rceil}$. The same vectors obstruct the
corresponding estimate for independent random signs.
An integral inequality of Rudelson and Vershynin gives the matching
order of the logarithmic loss for unit vectors. We also characterize
the functions in Talagrand's selection problem. For positive
nonincreasing functions $\xi$ the criterion is
$\int_1^\infty \xi(u)\,du/\sqrt u<\infty$.
\end{abstract}

\section{The question and the result}

Let $x_1,\ldots,x_n$ be unit vectors in a real Banach space $X$, and let
$g_1,\ldots,g_n$ be independent standard real Gaussian variables.
For $0<\delta<1$, suppose that
\begin{equation}\label{eq:gaussian}
E=\E\norm{\sum_{i=1}^n g_i x_i}_X\ge \delta n.
\end{equation}
Call $(s,t,J)$ admissible if $0<s,t\le 1$, $J\subseteq\{1,\ldots,n\}$,
$|J|\ge sn$, and
\begin{equation}\label{eq:lower}
\norm{\sum_{i\in J}a_i x_i}_X
\ge t\sum_{i\in J}|a_i| \qquad (a\in\R^n).
\end{equation}
Naor asks in \cite[Question 104]{Naor} whether some absolute $c>0$
always guarantees an admissible triple with $t\sqrt{s}\ge c\delta$.
We read the undefined upper limit $m$ in the Gaussian sum in that
question as $n$. This agrees with the list of vectors, the indexing of
$J$, and the use of one common index set in \cite[(158)--(161)]{Naor}.

Rudelson and Vershynin \cite[Theorem 7.4]{RV} obtain
$t\sqrt{s}\ge c_0\delta/(\log(2/\delta))^{3/2}$ for some absolute
$c_0>0$ under more general hypotheses. Their size parameter is
$\sqrt{s}$ in our notation, and their upper bound on the synthesis
operator follows for unit vectors by the triangle inequality and
Cauchy--Schwarz. We show that a loss of one power of the logarithm
is necessary and sufficient for unit vectors.

For $1\le m\le n$, define
\[
t_m=\max_{\substack{J\subseteq\{1,\ldots,n\}\\|J|=m}}
\ \inf_{\substack{a\in\R^J\\ \sum_{i\in J}|a_i|=1}}
\norm{\sum_{i\in J}a_i x_i}_X.
\]
By homogeneity this is the largest lower bound in
\eqref{eq:lower} attainable on some $m$-element subset.

\begin{theorem}\label{thm:main}
For each integer $L\ge 1$ and $n=4^L$, there exist $n$ unit vectors
in a finite-dimensional real $\ell_1$ space satisfying
\begin{equation}\label{eq:main}
\E\norm{\sum_{i=1}^n g_i x_i}_1
=\sqrt{\frac{2}{\pi}}\left(1+\frac L2\right)\sqrt n,
\qquad
t_m=2^{-\lceil\log_4 m\rceil}\quad(1\le m\le n).
\end{equation}
The maximum of $t\sqrt{s}$ over all admissible triples is exactly
$1/\sqrt n$.
\end{theorem}

\paragraph{A qualitative implication of earlier work.}
The negative answer alone also follows from Talagrand's construction
of a space of infratype two without type two \cite[Theorem~1.1]{Tal04}.
Mendelson and Vershynin \cite[Section~3]{MV} discuss the corresponding
obstruction to dimension-free comparison of the two constants.
Suppose Naor's bound held with constant $c$. In a space of
infratype two, every family of $m$ unit vectors admits signs with sum
of norm at most $I\sqrt m$, for a fixed $I$. Applying these signs on the
selected set gives $tm\le I\sqrt m$, where $m=|J|$. Since
$\E|g_1|\le E\le n\E|g_1|$ by conditioning on $g_1$ and by the
triangle inequality, $\delta=E/n$ belongs to $(0,1)$ and would give
\[
 cE/n\le t\sqrt s\le I/\sqrt n .
\]
This would imply Gaussian type two even for vectors of unequal norms.
For nonzero $y_1,\ldots,y_d$ take $k_i=\lceil N\norm{y_i}^2\rceil$
copies of $y_i/\norm{y_i}$, with $N$ a positive integer. Gaussian
stability and the preceding estimate give
\[
 \E\norm{\sum_{i=1}^d g_i\sqrt{k_i/N}\,\frac{y_i}{\norm{y_i}}}
 \le (I/c)\sqrt{\sum_{i=1}^d k_i/N}.
\]
Let $N$ tend to infinity. Convergence on the left holds in mean by
the triangle inequality. Conditioning on the Gaussian signs and using
Jensen's inequality yields
\[
 \sqrt{2/\pi}\,\E\norm{\sum_{i=1}^d\varepsilon_i y_i}
 \le \E\norm{\sum_{i=1}^d g_i y_i}
 \le (I/c)\Big(\sum_{i=1}^d\norm{y_i}^2\Big)^{1/2}
\]
for independent uniform signs $\varepsilon_i$. This is type two in
the convention of \cite[(1.2)]{Tal04}, a contradiction.
The construction below gives a quantitative obstruction in finite-dimensional
$\ell_1$ and computes every $t_m$.

\section{Proof of Theorem~\ref{thm:main}}

Use the complete rooted four-ary tree of depth $L$. The vertices at
level $j$ are the $4^j$ words of length $j$ over $\{0,1,2,3\}$,
including the empty word at level zero. Write $V$ for the vertex set.
Identify the leaves with $\{1,\ldots,n\}$ in any order and let $p_j(i)$
be the length-$j$ prefix of leaf $i$. Set
\[
w_j=
\begin{cases}
2^{-j-1} & 0\le j<L,\\
2^{-L}   & j=L,
\end{cases}
\qquad
x_i=\sum_{j=0}^L w_j e_{p_j(i)}\in X=\ell_1(V;\R),
\]
where $e_v$ denotes the coordinate unit vector at $v$.
The weights telescope since $2^{-j-1}=2^{-j}-2^{-(j+1)}$, giving
\begin{equation}\label{eq:tail}
\sum_{j=q}^L w_j=2^{-q}\qquad(0\le q\le L).
\end{equation}
Taking $q=0$ proves that $\norm{x_i}_1=1$.

\paragraph{The Gaussian sum.}
At a vertex $v$ of level $j$, exactly $4^{L-j}$ leaves have prefix $v$.
By independence, the sum of their Gaussian coefficients has the law
of $2^{L-j}g_1$. Write
$\gamma=\E|g_1|=2(2\pi)^{-1/2}\int_0^\infty u e^{-u^2/2}\,du=\sqrt{2/\pi}$.
Summing the expected absolute values of the coordinates gives
\begin{align*}
\E\norm{\sum_{i=1}^n g_i x_i}_1
&=\sum_{j=0}^L w_j\sum_{v\ \mathrm{at\ level}\ j}
  \E\left|\sum_{i:\,p_j(i)=v}g_i\right|\\
&=\gamma\sum_{j=0}^L w_j 4^j 2^{L-j}
=\gamma\sqrt n\sum_{j=0}^L 2^j w_j\\
&=\gamma\sqrt n\left(1+\frac L2\right).
\end{align*}
Every internal level contributes $\gamma\sqrt n/2$ and the leaf level
contributes $\gamma\sqrt n$. Linearity of expectation suffices across levels.

\paragraph{The exact lower constants.}
Fix $m$ and write $q=\lceil\log_4 m\rceil$. For $m=1$ the assertion
is immediate from normalization. Otherwise $1\le q\le L$ and
$4^{q-1}<m\le 4^q$. In any set $J$ of $m$ leaves, two distinct leaves
$i,h$ have the same length-$(q-1)$ prefix. Give them coefficients
$1/2,-1/2$ and all other leaves coefficient zero. The paths cancel
through level $q-1$, so \eqref{eq:tail} gives
\[
\tfrac12\norm{x_i-x_h}_1\le \sum_{j=q}^L w_j=2^{-q}.
\]
Thus $t_m\le 2^{-q}$. Conversely, choose a set $J$ of $m$ leaves with
distinct length-$q$ prefixes, possible since there are $4^q$ prefixes.
From level $q$ onward the paths of these leaves are pairwise disjoint.
Keeping only these coordinates yields
\[
\norm{\sum_{i\in J}a_i x_i}_1
\ge \sum_{j=q}^L w_j\sum_{i\in J}|a_i|
=2^{-q}\sum_{i\in J}|a_i|.
\]
This proves the second identity in \eqref{eq:main}.

For any admissible triple, $m=|J|\ge 1$ and
\[
t\sqrt s\le t_m\sqrt{m/n}
=2^{-q}\sqrt{m/n}\le 1/\sqrt n.
\]
Equality holds for any singleton with $s=1/n$ and $t=1$.
This proves Theorem~\ref{thm:main}.\hfill$\square$

\section{Consequences}

\paragraph{Failure of the uniform estimate.}
Set $\delta_L=\gamma(1+L/2)/\sqrt n$.
Then $0<\delta_L<1$ since $1+L/2\le 2^L=\sqrt n$ and $\gamma<1$.
The hypothesis \eqref{eq:gaussian} holds with equality, yet
\[
\max_{(s,t,J)\ \mathrm{admissible}}\frac{t\sqrt{s}}{\delta_L}
=\frac{1}{\gamma(1+L/2)}.
\]
For every $c>0$ we can take $L$ large enough to make this strictly less
than $c$. Moreover,
$\log(1/\delta_L)=L\log 2-\log(\gamma(1+L/2))$.
Thus along this sequence the best product has order
$\delta_L/\log(1/\delta_L)$.

\paragraph{Random signs.}
Let $\varepsilon_1,\ldots,\varepsilon_n$ be independent uniform signs.
For $S_m=\sum_{i=1}^m\varepsilon_i$, $1\le m\le n$, independence and
symmetry give $\E S_m^2=m$ and
$\E S_m^4=m+6\binom{m}{2}=3m^2-2m$, by retaining only monomials with
even multiplicities. H\"older's inequality gives
\[
m=\E\bigl(|S_m|^{2/3}|S_m|^{4/3}\bigr)
\le(\E|S_m|)^{2/3}(\E S_m^4)^{1/3},
\qquad \E|S_m|\ge \sqrt{m/3}.
\]
Using $m=4^{L-j}$ at every level-$j$ vertex as in the Gaussian computation,
we obtain
\[
\E\norm{\sum_{i=1}^n\varepsilon_i x_i}_1
\ge \frac{1}{\sqrt3}\left(1+\frac L2\right)\sqrt n.
\]
Taking $\delta=(1+L/2)/\sqrt{3n}\in(0,1)$, the same deterministic
maximum $1/\sqrt n$ gives $t\sqrt{s}/\delta\le\sqrt3/(1+L/2)$ for
every admissible triple. Hence the analogous implication with independent
uniform signs also fails.

\section{A matching bound from the combinatorial dimension}

For completeness we derive the matching estimate for unit vectors
from \cite[Theorem 6.5]{RV}. For arbitrary data satisfying
\eqref{eq:gaussian}, let
\[
A=\{(x^*(x_i))_{i=1}^n : x^*\in B_{X^*}\}\subseteq [-1,1]^n.
\]
This is a compact symmetric convex set, by restriction to the
finite-dimensional span of the vectors and Hahn--Banach.
For $u>0$, write $v(A,u)$ for the largest size of a set $J$ admitting
thresholds $(h_i)_{i\in J}$ such that for every $B\subseteq J$ some
$z\in A$ satisfies $z_i\ge h_i+u$ on $B$ and $z_i\le h_i$ on
$J\setminus B$, as in \cite[p.~604]{RV}. Thus $v(A,u)\le n$ and
$v(A,u)=0$ for $u>2$.

If $d=v(A,u)>0$, take such a set $J$ of size $d$. For any coefficients
$a_i$, use $B=\{i\in J:a_i\ge 0\}$ and then $J\setminus B$
to obtain $z,z'\in A$, respectively. Since $(z-z')/2\in A$,
\[
\norm{\sum_{i\in J} a_i x_i}_X
\ge \frac12\sum_{i\in J} a_i(z_i-z'_i)
\ge \frac u2\sum_{i\in J}|a_i|.
\]
In particular $t_d\ge u/2$.

By Hahn--Banach and \cite[Theorem 6.5, (6.9)]{RV}, for an absolute $C\ge 1$,
\begin{equation}\label{eq:RV}
\delta\sqrt n\le \frac E{\sqrt n}
=\frac{1}{\sqrt n}\E\sup_{z\in A}\sum_{i=1}^n g_i z_i
\le C\int_0^2\sqrt{v(A,u)}\,du.
\end{equation}
Take $b=\delta/(2C)$. The part below $b$ contributes at most
$\delta\sqrt n/2$ after multiplication by $C$. Integration against
$du/u$ on $[b,2]$ therefore gives some $u\in[b,2]$ with
\[
u\sqrt{v(A,u)}\ge \frac{\delta\sqrt n}{2C\log(2/b)}.
\]
For $d=v(A,u)$ and a witnessing set $J$, the admissible triple
$s=d/n$, $t=u/2$, $J$ thus satisfies
\[
t\ge\frac{\delta}{4C},\qquad
t\sqrt s\ge\frac{\delta}{4C\log(4C/\delta)}.
\]
This proves the claimed order. The tree examples give the converse
even for every sufficiently small $\delta$, by choosing $L$ with
$\delta_{L+1}<\delta\le\delta_L$ and using $\delta_L<2\delta_{L+1}$.

Rudelson and Vershynin \cite[Proposition 6.6]{RV} already give a
logarithmic gap between the normalized Rademacher supremum and
$\sup_{u>0}u\sqrt{v(A,u)}$ for general bounded classes.
Their construction uses a finite class. Passing to its symmetric convex
hull can increase the combinatorial dimension. The path construction
above gives the obstruction directly for unit vectors.

A related critical sum appears in random matching on trees.
For a balanced tree with branching factor four, edge ratio $1/2$ and
depth $L$, the estimate of Abrahamson, Csaba and Shokoufandeh
\cite[Theorem~1]{ACS} for two random multisets of $4^L$ leaves
has order $L\,2^L$. In our setting the coefficients at the leaves are
independent Gaussians, and the same tree also determines the best lower
constant for each subset size.

\section{The functions in Talagrand's selection problem}\label{sec:profile}

We now let the required lower bound depend on the subset size, as in
\cite[Corollary~1.2 and the following remark, p.~42]{Tal}, with Gaussian
variables and $\|x_i\|\le1$. Given $\xi\colon[1,\infty)\to(0,\infty)$,
call it admissible if there is a constant $K\ge1$ such that every such
family with $E>0$ admits an integer $1\le m\le n$ with
\begin{equation}\label{eq:admit}
  m\ge \frac{E^2}{Kn}
  \qquad\text{and}\qquad
  t_m\ge \xi\left(\frac{Knm}{E^2}\right).
\end{equation}
Here $E$ is the Gaussian expectation and $t_m$ denotes the best lower
constant on an $m$-element subset, as above. The upper $\ell_1$ estimate
with constant one follows from the triangle inequality.

\begin{theorem}\label{thm:profile}
A positive nonincreasing function $\xi$ is admissible if and only if
\begin{equation}\label{eq:integral}
  \int_1^\infty \xi(u)\,\frac{du}{\sqrt u}<\infty .
\end{equation}
In particular, $u^{-1/2}(\log(eu))^{-p}$ is admissible for $p>1$
and fails at $p=1$ and below.

For an arbitrary positive function define, for $h>0$ and integers $m\ge1$,
\[
 b_h(m)=\min\bigl(\{1\}\cup
 \{\xi(hk): k\in\mathbb N,\ 1\le k\le m,\ hk\ge1\}\bigr).
\]
Then $\xi$ is admissible if and only if
\begin{equation}\label{eq:sample}
  \sup_{h>0}\ \sqrt h\sum_{j=0}^\infty 2^j b_h(4^j)<\infty .
\end{equation}
\end{theorem}

\begin{proof}
We first bound the Gaussian expectation in terms of the sequence
$(t_m)$. This sequence is nonincreasing, since restricting a set
preserves any valid lower estimate. The upper bound in \eqref{eq:RV} used only $\norm{x_i}\le1$.
By the shattering argument above,
$v(A,u)\ge m$ implies $u\le 2t_m$. Expanding
$\sqrt{v}=\sum_{m=1}^{v}(\sqrt m-\sqrt{m-1})$ in the integral of
\cite[Theorem~6.5]{RV} gives
\begin{equation}\label{eq:profilebound}
 \frac{E}{\sqrt n}
 \le 2C\sum_{m=1}^n(\sqrt m-\sqrt{m-1})t_m
 \le 4C\sum_{4^j\le n}2^j t_{4^j}.
\end{equation}
The second inequality groups $4^j\le m<4^{j+1}$.

Let $B$ denote the supremum in \eqref{eq:sample}. If $B$ is finite,
take $\sqrt K>4CB$ with $K\ge1$. Suppose \eqref{eq:admit} fails
for a family with $E>0$, and put $h=Kn/E^2$. Then $t_m\le1$ and
$t_m\le t_k<\xi(hk)$ whenever $k\le m$ and $hk\ge1$. Thus
$t_m\le b_h(m)$ for every $m$. Multiplying \eqref{eq:profilebound}
by $\sqrt h$ gives $\sqrt K\le4CB$, a contradiction.

Conversely, suppose $B=\infty$ and fix any $K\ge1$. Choose $h>0$ and
a finite $L\ge1$ such that
\[
  \frac{\sqrt{2/\pi}}{4}\sqrt h
      \sum_{j=0}^L 2^j b_h(4^j)>\sqrt K .
\]
On the four-ary tree of depth $L$, put $T_j=b_h(4^j)/2$ for
$0\le j\le L$, $T_{L+1}=0$, and give level $j$ weight $T_j-T_{j+1}$.
These weights are nonnegative and the path norms are $T_0\le1/2$.
The calculation by levels gives the expectation $E_0$ before scaling,
\[
  \frac{E_0}{\sqrt n}
  =\sqrt{2/\pi}\sum_{j=0}^L 2^j(T_j-T_{j+1})
  =\sqrt{2/\pi}\left(T_0+\frac12\sum_{j=1}^L2^j T_j\right)
  > \sqrt{K/h}.
\]
Multiply every vector by $\rho=\sqrt{Kn/h}/E_0<1$.
Now $E=\rho E_0$ gives exactly $Kn/E^2=h$. If $hm\ge1$, put
$q=\lceil\log_4 m\rceil$. The same pair of leaves as before gives
$t_m\le\rho T_q$ for $m\ge2$, and the norm gives this for $m=1$.
Since $m\le4^q$, we have
\[
 t_m\le \tfrac12 b_h(4^q)\le\tfrac12\xi(hm)<\xi(hm).
\]
Hence no $m$ satisfies \eqref{eq:admit}.

Finally suppose $\xi$ is nonincreasing. If \eqref{eq:sample} holds, setting $h=1$ gives convergence of $\sum_{j\ge0}2^j\xi(4^j)$,
since only finitely many terms can be capped at one before multiplication
by $2^j$. Integration over $[4^j,4^{j+1}]$ now gives \eqref{eq:integral}.
Conversely, for any $h>0$, the terms with $r=h4^j<4$ in
\eqref{eq:sample} sum to at most $4$, including the factor $\sqrt h$.
For $r\ge4$ each term satisfies
\[
  \sqrt r\, b_h(4^j)\le\sqrt r\,\xi(r)
  \le\int_{r/4}^r \xi(u)\,\frac{du}{\sqrt u}.
\]
The intervals have disjoint interiors, so \eqref{eq:integral} implies the uniform bound.
The logarithmic example follows by integrating
$1/(u(\log(eu))^p)$ for $p\ge0$, and comparison with $p=0$
excludes negative $p$.
\end{proof}

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, drafted the
manuscript, wrote the Lean code and performed internal AI reviews.
No independent human peer review is claimed.

\end{document}